\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{Coherence under a permutation-averaged quantum lift of a many-to-one map, with the truncated Collatz map as an example}
\author{Travis Scheidl\\Independent researcher, New Maryland, New Brunswick, Canada\\ORCID: 0009-0003-5185-046X\\E-mail: tscheidl@gmail.com}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a finite deterministic map, grouped Kraus lifts --- the $C_{0}$ procedure of coherification theory, with fiber ordering as tie-breaking --- are averaged over all fiber orderings. Within the convex hull of grouped lifts, the average is the unique channel invariant under fiber relabeling. Combined with a dephasing dial $\gamma\in[0,1]$, its coherence weights are exactly $(1-\gamma)/\max(\text{fiber sizes})$ between non-colliding preimages and zero between distinct colliding preimages. The zero is unavoidable in every lift: coherence multipliers form a Gram matrix with zero entries on collisions. Populations follow the classical pushforward exactly at every $\gamma$. For the truncated Collatz map with overflow sink, coherence confined to the cycle $\{1,2,4\}$ decays by exactly $(1-\gamma)^3/4$ per three-step lap for $N\ge 4$, and by $(1-\gamma)^3/8$ under wrap-around boundary; population fate is boundary-dominated. A second example, $x\mapsto x^2\bmod 2^N$, checks the fiber-size weights without Collatz structure. No claim is made about the Collatz conjecture, infinite registers, or symmetrizations outside the grouped hull.

\end{abstract}

\section*{1. Introduction and scope}

Quantum lifts of a classical transition matrix --- quantum channels whose complete decoherence reproduces the classical dynamics --- and the non-uniqueness of such lifts are known from coherification theory [1]. Korzekwa, Czach\'orski, Pucha\l{}a and \.Zyczkowski study, for a classical stochastic transition matrix T, all quantum channels whose classical action is T, and ask for maximally coherent ones. For a deterministic map, one family in that theory, their $C_{0}$ procedure, produces exactly the grouped Kraus lifts studied here, with the ordering of each fiber appearing as tie-breaking among equal entries of T (\S{}2). This note therefore claims neither the lift framework, nor the grouped construction, nor non-uniqueness. It asks a narrower question inside that known framework: if the tie-breaking is averaged away uniformly, what channel results, what coherence does it preserve exactly, and what coherence can no lift preserve at all?

The motivating question behind the note is older and less precise than the results. Whole numbers can be pictured as "ghosts" or "shadows" of an underlying quantum register: classical arithmetic is what measurement sees, while coherence between integers lives off-diagonal and is invisible to any single measurement in the integer basis. That picture has a long lineage --- Wheeler's it-from-bit [2], p-adic quantum mechanics [3], noisy quantum cellular automata embedding classical Markov chains with a dephasing parameter [4,5], and a quantum-oscillator dictionary for the Collatz map [6] --- and none of it is claimed here as new (\S{}7). The picture is useful only insofar as it can be made exact, and making it exact is what forced the scope down: a finite deterministic map, a known family of lifts, one average, and closed-form weights.

Scope, stated once and governing every section: we study finite deterministic maps and the convex hull of their grouped lifts. We make no claim about the Collatz conjecture, about infinite registers, or about any physical ontology of integers. The truncated Collatz map of \S{}5 is a worked example with a chosen boundary; its population fate is boundary-dominated and no convergence reading is available from anything proved here.

Results, at their exact ceiling. Averaging the grouped lifts over all fiber orderings gives, within the grouped convex hull, the unique channel invariant under fiber relabeling (Lemma 1, \S{}3). Combined with a dephasing dial $\gamma\in[0,1]$ --- itself known technique since Avalle and Serafini [4] --- the averaged channel multiplies coherence between non-colliding preimages by exactly $(1-\gamma)/\max(\text{fiber sizes})$, and coherence between distinct colliding preimages by zero (Theorem 1). The zero is not an artefact of grouping or averaging: in every lift, coherence multipliers form a Gram matrix with zero entries on collisions, so no subspace of dimension at least two spanned by colliding preimages is decoherence-free in the sense defined in \S{}4 (Theorem 3, an explicit classification specialising known Schur/Gram structure). Populations follow the classical pushforward exactly at every $\gamma$ (Theorem 2, a textbook dephasing instance, cited as such). On the truncated Collatz map, coherence confined to the cycle $\{1,2,4\}$ decays by exactly $(1-\gamma)^3/4$ per three-step lap under overflow-sink or cap boundaries and $(1-\gamma)^3/8$ under wrap-around, in each case for $N\ge 4$ (Theorem 4 and \S{}5); a second map, $x\mapsto x^2\bmod 2^N$, confirms the fiber-size weights where no Collatz structure is present (\S{}6). Symmetrizations outside the grouped hull are not excluded, and \S{}8 says what that leaves open.

\section*{2. Ordering dependence within the known lift set}

Let X be a nonempty finite set, f : X $\to$ X any map, H = $\mathbb{C}^X$ with basis $|x\rangle$, and $F_{y}$ = $f^{-1}(y)$ the fibers of f. A \emph{lift} of f is a CPTP map $\Phi$ with $\Phi$($|x\rangle$$\langle x|$) = $|f(x)\rangle$$\langle f(x)|$ for all x: complete decoherence in the basis $\{|x\rangle\}$ reproduces the classical dynamics. This is the deterministic case of the coherification setup of Korzekwa et al. [1], where T is a general stochastic matrix.

A \emph{grouped lift} is defined by an ordering $o_{y}$ of each fiber. Writing $x_{y,k}$ for the element at position k = 0, 1, \ldots{} of $o_{y}$, the Kraus operators

\[K_k=\sum_{y:\,|F_y|>k}|y\rangle\langle x_{y,k}|\]

define a CPTP lift: each x occurs in exactly one term, so $\sum_k K_k^{\dagger}K_k=\sum_x|x\rangle\langle x|=I$. For deterministic T --- with $T_{y,x}$ the probability of the transition x $\to$ y, so T is column-stochastic and row y has ones exactly on $F_{y}$ --- these are precisely the Kraus operators of Korzekwa et al.'s $C_{0}$ procedure (\S{}III B 2, Eqs. (32)--(35) of [1]), in which the i-th Kraus operator keeps, in every row, only the i-th largest entry, square-rooted, and zeroes the rest; equal entries make the choice of which preimage occupies slot k a tie-break, i.e. an ordering $o_{y}$. Grouped lifts, and the dependence of coherence on the tie-breaking, are therefore known. What follows in this section is a concrete instance, included because it is the instance that motivated the average, and because it shows exactly how large the convention-dependence can be.

Take the truncated Collatz map $f_{N}$ on X = $\{0,\ldots,2^N-1\}$ with overflow sink: $f(0)$ = 0; even x > 0 maps to x/2; odd x maps to 3x+1 if $3x+1<2^N$ and to 0 otherwise. The cycle 1$\to$4$\to$2$\to$1 survives truncation. Let $C_{\mathrm{cyc}}$ denote the sum of absolute coherences between distinct cycle states. With fibers ordered by increasing preimage ("sorted"), the grouped lift preserves cycle coherence exactly: from the uniform superposition over nonzero x, $C_{\mathrm{cyc}}$(t) is frozen at $6/(2^N-1)$ for all t at every $N\ge 4$. Proof: the cycle states occupy position 0 in their fibers ($F_{4}$ = $\{1,8\}$ sorted puts 1 first; $F_{2}$, $F_{1}$ are singletons for $N\ge 4$), so $K_{0}$ permutes the cycle basis and every other $K_{k}$ annihilates it --- the cycle span is a genuine decoherence-free subspace (\S{}4) --- and the only inflow preimage, 8, sits at position 1 of $F_{4}$, so no coherence flows in. With fibers ordered in decreasing preimage order ("reversed"), $C_{\mathrm{cyc}}$(t) is driven to zero, but not at once: at $N=4$, from the same start, $C_{\mathrm{cyc}}$ = 0.400, 0.400, 0.133, 0 at $t=0, 1, 2, 3$ (inflow from x = 8 at $t=1$), and for $N=6$,\ldots{},10 it first rises above its initial value before reaching 0 by $t=13$. One map and one construction, differing only in tie-breaking, thus give frozen versus annihilated cycle coherence. Meanwhile the overflow-sink population at $N=4$, from the uniform nonzero start, tends to 0.733 (reached by $t=5$) under either ordering, a first sign that population statements in this model are truncation statements (\S{}5).

Two morals, both already available from [1] in general form. First, coherence preservation by a grouped lift can be bought entirely with an ordering convention; any headline of the form "this lift has a decoherence-free cycle" is a statement about the convention until the convention is justified or removed. Second, the natural removal is averaging: the ordering is a labelling choice inside each fiber, and a channel that depends on it depends on names the classical map itself does not distinguish. Section 3 averages over all orderings and computes the result exactly. The optimisation direction is opposite to coherification proper, which maximises coherence over the lift set [1]; here the tie-breaking freedom is symmetrised away to its mean, and the price of the symmetrisation turns out to be exact.

\emph{Ceiling of this section:} a concrete Collatz instance of Korzekwa tie-breaking and of convention-dependence. No discovery claim about non-uniqueness, and no claim about any other author's work beyond the citation above.

\section*{3. Permutation-averaged lift and dial}

Keep X, f, $F_{y}$ as in \S{}2. Let $\Phi_{o}$ be the grouped lift for an ordering tuple o = $(o_y)_y$, and let $\Phi_{\mathrm{avg}}$ be the uniform average of $\Phi_{o}$ over all independent fiber orderings. Let $\Phi_{\mathrm{classical}}$ be the fully dephasing lift with Kraus operators $|f(x)\rangle$$\langle x|$ --- the environment records the preimage exactly --- and for $\gamma\in[0,1]$ set

\[\Phi_{\gamma} = \gamma \Phi_{\mathrm{classical}} + (1-\gamma) \Phi_{\mathrm{avg}}.\]

The dial $\gamma$ interpolates between the classical channel ($\gamma=1$) and the averaged coherent lift ($\gamma=0$) at fixed classical dynamics. Embedding classical dynamics in a one-parameter family of quantum channels with a dephasing dial is known technique [4,5]; the differences here are that f is a global deterministic map rather than a local stochastic lattice rule, that the damping weights below come from fiber sizes rather than a uniform factor, and that the dial mechanics differ: in [4] a dephasing channel damps coherences by $\sqrt{1-\xi}$, whereas $\gamma$ here is a convex-mixture weight, giving the factor (1-$\gamma$). Averaging over a group action is likewise textbook --- twirling, in the randomised-benchmarking lineage [7] --- and the specific group here is the fiber-permutation group G = $\prod_y\mathrm{Sym}(F_y)$ acting on ordering tuples. "Canonical" is used in this note only with its scope attached: uniqueness within the grouped convex hull, under fiber-relabeling invariance.

\begin{lemma}[canonicity, hull-scoped]
Call a channel $\Phi$ invariant under fiber relabeling if $\Phi(P_\pi\rho P_\pi^{\dagger})=\Phi(\rho)$ for all $\pi$ $\in$ G and all $\rho$, where $P_\pi$ is the permutation unitary --- input-invariance, expressing that fiber labels are input names the classical map does not distinguish. $\Phi_{\mathrm{avg}}$ is the unique channel in the convex hull of grouped lifts invariant under fiber relabeling.

\end{lemma}
\begin{proof} G acts on ordering tuples by relabeling: $\pi\cdot o$ is the tuple in which $\pi(x)$ occupies the position x occupied in o. This action is free and transitive --- |G| = $\prod_y|F_y|!$ equals the number of ordering tuples, and per-fiber permutations map any tuple to any other --- and $\Phi_{\pi\cdot o}=\Phi_o\circ\mathrm{Ad}_{\pi^{-1}}$, because relabeling inputs relabels positions within fibers while $f\circ\pi=f$. Twirling any convex combination $\Phi$ of grouped lifts over G, i.e. averaging $\Phi\circ\mathrm{Ad}_{\pi^{-1}}$ over $\pi$ $\in$ G, therefore gives the uniform average $\Phi_{\mathrm{avg}}$, since each ordering tuple occurs exactly once in the orbit. An invariant $\Phi$ equals its own twirl, hence equals $\Phi_{\mathrm{avg}}$. Invariance of $\Phi_{\mathrm{avg}}$ itself follows from $f\circ\pi=f$ for $\pi$ $\in$ G: $\Phi_{\mathrm{avg}}(P_\pi\rho P_\pi^{\dagger})=\Phi_{\mathrm{avg}}(\rho)$. \end{proof}

Numerically, the invariance deviation is at most $1.2\times10^{-16}$ in the tested cases (Appendix). The caveat matters and is part of the statement: uniqueness is within the grouped convex hull under this invariance, and the hull restriction does the work. Invariance alone, outside the hull, does not select $\Phi_{\mathrm{avg}}$: $\Phi_{\mathrm{classical}}$ and every $\Phi_{\gamma}$ are invariant, and for injective f the group G is trivial, invariance is vacuous, and $\Phi_{\mathrm{classical}}$ $\ne$ $\Phi_{\mathrm{avg}}$. At the extremes the average is likewise vacuous: for injective f the hull is a single unitary lift, and for constant f every grouped lift already equals $\Phi_{\mathrm{classical}}$. Other symmetrizations outside the hull --- for example Gram matrices from other kernel choices in the classification of \S{}4, or optimal coherifications in the sense of [1] --- are not excluded, not competed with, and not claimed to coincide with $\Phi_{\mathrm{avg}}$.

\begin{theorem}[closed form]
For general finite f,

\[\Phi_{\gamma}(|x\rangle\langle x'|) = w_\gamma(x,x') |f(x)\rangle\langle f(x')|,\]

where w = 1 if x = $x'$; w = 0 if x $\ne$ $x'$ and $f(x)$ = f($x'$); and w = (1-$\gamma$)/max($|F_{f(x)}|$, $|F_{f(x')}|$) otherwise. $\Phi_{\gamma}$ is CPTP for $\gamma\in[0,1]$.

\end{theorem}
\begin{proof} In the grouped lift $\Phi_{o}$, $K_{k}$$|x\rangle$ is $|f(x)\rangle$ if x sits at position k in $o_{f(x)}$ and 0 otherwise, so $\Phi_{o}$($|x\rangle$$\langle x'|$) = $|f(x)\rangle$$\langle f(x')|$ if $\mathrm{pos}_o(x)=\mathrm{pos}_o(x')$ and 0 otherwise. Average over uniform independent orderings. If x = $x'$, positions always agree and the average is 1. If x $\ne$ $x'$ but $f(x)$ = f($x'$), x and $x'$ are distinct elements of one ordering, positions always differ, and the average is 0. If $f(x)$ $\ne$ f($x'$), the positions are independent and uniform on {0,\ldots{},a-1} and {0,\ldots{},b-1} with a = $|F_{f(x)}|$, b = $|F_{f(x')}|$, so P(equal) = $\sum_{k<\min(a,b)}$ (1/a)(1/b) = min(a,b)/(ab) = $1/\max(a,b)$. This gives $\Phi_{\mathrm{avg}}$ ($\gamma=0$). $\Phi_{\mathrm{classical}}$ kills every off-diagonal, since its Kraus operators give $\Phi_{\mathrm{classical}}$($|x\rangle$$\langle x'|$) = $\delta_{x,x'}$$|f(x)\rangle$$\langle f(x)|$, so the convex combination multiplies off-diagonal weights by (1-$\gamma$) and leaves the diagonal weight 1. CPTP: grouped lifts are CPTP (\S{}2), and averages and convex combinations of CPTP maps are CPTP. \end{proof}

The weights have a plain reading. Coherence between two preimages survives the average exactly when the random tie-breaking happens to assign them the same slot, and the larger fiber dilutes that chance: the survival probability is the reciprocal of the larger fiber size. Colliding preimages never share a slot, so their coherence is averaged to zero --- and \S{}4 shows every lift, averaged or not, does the same. Exhaustive checks: averaging over all 10,080 fiber orderings of the truncated Collatz map at $N=4$, and over all 96 orderings of the square map of \S{}6 at $N=3$, reproduces the closed form exactly (maximum deviation 0.0 in floating point; Appendix).

\section*{4. What every lift must do}

Theorem 1 describes one averaged channel. This section describes the whole design space, and in doing so removes any hope that a cleverer choice of lift could preserve what the average destroys. The technique is known: Schur-product channels $\rho$ $\mapsto$ $\rho$ $\circ$ X with X a correlation matrix (positive semidefinite, unit diagonal) are a standard class [1,8,9], and Gram-matrix multipliers are textbook by 2018 [9]; precisely, every lift below is a Schur multiplier in the input basis followed by the classical pushforward, since $\Phi$ is not $\rho$ $\mapsto$ $\rho$ $\circ$ X on one basis when f collapses basis states. Complex phases in the multipliers are allowed by the classification and never occur in the grouped hull, where multipliers lie in {0} $\cup$ {$1/\max$}. Theorem 3 is claimed only as an explicit classification for deterministic f, converse included --- corollary-flavoured, not new machinery.

\begin{theorem}[populations classical at every $\gamma$]
For any state $\rho$, the diagonal of $\Phi_{\gamma}$($\rho$) is the classical pushforward of the diagonal of $\rho$ under f, independent of $\gamma$: $[\Phi_\gamma(\rho)]_{y,y}=\sum_{x\in F_y}\rho_{x,x}$.

\end{theorem}
\begin{proof} By Theorem 1 and linearity, $\Phi_{\gamma}$($\rho$) = $\sum_{x,x'}$ $w_\gamma(x,x')$ $\rho_{x,x'}$ $|f(x)\rangle$$\langle f(x')|$. The (y,y) diagonal entry collects pairs with $f(x)$ = f($x'$) = y; all such terms with x $\ne$ $x'$ have w = 0, and x = $x'$ terms have w = 1. \end{proof}

This is an instance of textbook dephasing behaviour --- populations preserved, coherence damped [8,9] --- and is cited as such, not as a discovery. Its role in the note is to make the motivating picture precise at the level where it is true: measured integers follow classical arithmetic exactly at every $\gamma$; everything quantum in the model lives off-diagonal, and the dial touches coherence only. Numerically the population deviation from $\gamma=1$ is exactly 0.0 in all tested cases (Appendix).

\begin{theorem}[collision coherence dies in every lift; classification]
Let $\Phi$ be any lift of f. If x $\ne$ $x'$ and $f(x)$ = f($x'$), then $\Phi$($|x\rangle$$\langle x'|$) = 0. More generally, every lift has the form $\Phi$($|x\rangle$$\langle x'|$) = $m_{x,x'}$ $|f(x)\rangle$$\langle f(x')|$ where M = ($m_{x,x'}$) is positive semidefinite, $m_{x,x}$ = 1, and $m_{x,x'}$ = 0 on collisions; conversely, every such M arises from a lift.

\end{theorem}
\begin{proof} By Stinespring dilation, $\Phi$($\rho$) = $\mathrm{Tr}_E(V\rho V^{\dagger})$ for an isometry $V:H\to H\otimes H_E$. The lift condition $\Phi$($|x\rangle$$\langle x|$) = $|f(x)\rangle$$\langle f(x)|$ is pure, which forces product form V$|x\rangle$ = $|f(x)\rangle$ $\otimes$ $|e_x\rangle$ for unit vectors $|e_x\rangle$. Then $\Phi$($|x\rangle$$\langle x'|$) = $\langle e_{x'}|e_x\rangle$ $|f(x)\rangle$$\langle f(x')|$, so $m_{x,x'}$ = $\langle e_{x'}|e_x\rangle$ is (the transpose of) a Gram matrix: positive semidefinite with unit diagonal. The isometry condition gives $\langle x'|x\rangle$ = $\langle Vx'|Vx\rangle$ = $\langle f(x')|f(x)\rangle$$\langle e_{x'}|e_x\rangle$. If $f(x)$ = f($x'$) with x $\ne$ $x'$, the left side is 0 and $\langle f(x')|f(x)\rangle$ = 1, so $m_{x,x'}$ = 0. Conversely, given M positive semidefinite with unit diagonal and collision zeros, take Gram vectors $|e_x\rangle$ for $M^{\mathsf{T}}$ (also positive semidefinite) so that $\langle e_{x'}|e_x\rangle$ = $m_{x,x'}$, and define V as above; V is an isometry because for x $\ne$ $x'$ either $f(x)$ $\ne$ f($x'$) (system factor orthogonal) or $m_{x,x'}$ = 0 (environment factor orthogonal), and partial trace over E gives a CPTP lift with multipliers M. \end{proof}

Three consequences. First, decoherence-free subspaces. Call a subspace of dimension at least two decoherence-free for $\Phi$ if $\Phi$ restricts to it as unitary conjugation, so encoded information is preserved [14]. No lift --- grouped, averaged, optimal coherification, or otherwise --- has a decoherence-free subspace spanned by colliding preimages: distinct colliding inputs x, $x'$ share the single output $|f(x)\rangle$$\langle f(x)|$, so no unitary restriction can separate them; indeed $(|x\rangle+|x'\rangle)/\sqrt{2}$ and $|x\rangle$ have the same pure output, purity preserved and information destroyed. The exact proved statement is the multiplier zero above; the DFS sentence is its corollary. (The sorted-order cycle span of \S{}2 is, by contrast, a genuine decoherence-free subspace of that grouped lift.) Coherence preservation in any lift is preservation between non-colliding pairs only, and in a grouped lift it is preservation by ordering choice (\S{}2). Second, choosing a lift is exactly choosing a Gram matrix M obeying the collision constraint; $\Phi_{\mathrm{avg}}$ is the choice $m_{x,x'}$ = $1/\max$($|F_{f(x)}|$, $|F_{f(x')}|$) off collisions ($\gamma=0$), and Lemma 1 says it is the unique such choice in the grouped hull invariant under fiber relabeling. Third, the classification bounds what extensions could ever show: any future symmetrization, inside or outside the hull, still has collision zeros, so the negative result is robust to the canonicity scope. What is not claimed: any infinite-dimensional version. X is finite throughout, and \S{}8 lists the infinite-register question as open, not as a corollary.

\section*{5. Truncated Collatz example}

Return to $f_{N}$ on $\{0,\ldots,2^N-1\}$ with overflow sink (\S{}2). The general theorems apply verbatim; the example's content is fiber arithmetic on the cycle and an honest account of the boundary.

\begin{theorem}[exact cycle decay, sink boundary, $N\ge 4$]
|$F_{4}$| = 2 (preimages 1 and 8), |$F_{2}$| = |$F_{1}$| = 1 (preimages 4; 2). Coherence supported inside the cycle $\{1,2,4\}$ is multiplied over one three-step lap by exactly $(1-\gamma)^3/4$; in particular $C_{\mathrm{cyc}}$ $\to$ 0 geometrically at every $\gamma$, including $\gamma=0$.

\end{theorem}
\begin{proof} $f(x)$ = 4 requires x = 8 (even) or 3x+1 = 4, x = 1 (odd); overflow maps to 0, not 4, and 8 $\in$ X since $2^N$ > 8, so no further preimages exist at any $N\ge 4$. (At $N=3$, 8 $\notin$ X, all three cycle fibers are singletons, and cycle coherence is preserved exactly --- the stated rate needs $N\ge 4$.) $f(x)$ = 2 requires x = 4, since 3x+1 = 2 has no integer solution. $f(x)$ = 1 requires x = 2, since 3x+1 = 1 gives x = 0, not odd. Each cycle pair (x,$x'$), x $\ne$ $x'$, traverses three steps whose Theorem 1 denominators are, in some order, the max-fiber pairs (2,1), (1,1), (1,2) up to permutation --- for the pair (1,2): steps (4,2), (2,1), (1,4) contribute weights 1/2, 1, 1/2 at $\gamma=0$ --- so the product over a lap is $(1-\gamma)^3/4$. Support inside the cycle stays inside, since f maps the cycle to itself; f permutes $\{1,2,4\}$, hence permutes the six ordered pairs, so no two pairs merge and there is no inflow term; $C_{\mathrm{cyc}}$, a sum of absolute pair coherences each scaled by $(1-\gamma)^3/4$, scales by the same factor. \end{proof}

Verified exactly: cycle-confined coherence ratios over three steps are 0.250000, 0.105469, 0.031250 at $\gamma=0$, 0.25, 0.5, matching $(1-\gamma)^3/4$ to all printed digits (Appendix). The contrast with \S{}2 is the example's point: the sorted-order grouped lift freezes $C_{\mathrm{cyc}}$ at $6/(2^N-1)$ forever, the reversed-order lift drives it to zero after a transient (\S{}2), and the permutation average decays it geometrically at an exact rate. Coherence preservation was bought with an ordering; the average states the price.

From a uniform superposition the transient is richer, because coherence flows into the cycle from its feeding tree before it decays. At $\gamma=0$: $N=4$ gives $C_{\mathrm{cyc}}$ = 0.400 at $t=1$, 0.167 at $t=3$, 0.0417 at $t=6$, 0.00260 at $t=12$; $N=6$ rises from an initial 0.0952 to 0.111 at $t=3$ before falling to 0.0375 at $t=12$; $N=8$ peaks near 0.0377 at $t=6$ (initial 0.0235); $N=10$ peaks near 0.0137 at $t=9$ (initial 0.00587); in each case $C_{\mathrm{cyc}}$ is at most $1\times10^{-4}$ by $t=30$. Transient concentration followed by geometric decay is the opposite of a decoherence-free subspace, and no figure in this note may suggest otherwise.

Boundary robustness is load-bearing, because the sink swallows most of the population: from a uniform start, sink population at $t=60$ is 0.524, 0.573, 0.668 at $N=6$, 8, 10 (0.733 at $N=4$). Theorems 1--3 are boundary-independent, being statements about general finite f. Theorem 4's rate and every population fate are not. Three alternative boundaries were computed ($\gamma=0$, uniform nonzero start, 60 steps; rates stated for $N\ge 4$). Definitions: wrap, $f(0)$ = 0, even x > 0 maps to x/2, odd x maps to $(3x+1)\bmod 2^N$; cap, $f(0)$ = 0, even x > 0 maps to x/2, odd x maps to $\min(3x+1,2^N-2)$, so the sink state 0 is unreachable from nonzero x and "sink population" under cap is population at 0, identically zero; Syracuse as defined below the table.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lllll@{}}
\toprule
boundary & $|F_4,F_2,F_1|$ & lap ratio & sink$_{60}$ $N=6/8/10$ & cycle pop$_{60}$ $N=8$ \\
\midrule
sink (original) & 2,1,1 & 0.250 & 0.524/0.573/0.668 & 0.428 \\
wrap mod $2^N$ & 2,2,1 & 0.125 & 0.048/0.012/0.017 & 0.988 \\
cap at $2^N-2$ & 2,1,1 & 0.250 & 0/0/0 & 0.428 \\
Syracuse odd-only & $F_1$ grows: $[1,5,21,85,\ldots]$ & fixed point, no lap & 0.344/0.508/0.606 & pop$_1$ 0.492 ($N=8$) \\
\bottomrule
\end{tabular}
\caption{Boundary dependence at $\gamma=0$, uniform nonzero start (uniform over odd residues for Syracuse), 60 steps; rates for $N\ge 4$.}
\end{table}

Wrap-around changes |$F_{2}$| to 2 for $N\ge 4$ --- an odd solution of $3x+1\equiv2\pmod{2^N}$ exists --- halving the lap factor to $(1-\gamma)^3/8$ (at $N=3$ the wrap lap ratio is 1/4, not 1/8). The cap keeps the rate but sink population is identically zero, non-cycle population sitting in other cap cycles; cycle population matches the sink case at every N tested, since overflow population never reaches $\{1,2,4\}$ under either boundary. The Syracuse odd-only map [15] --- domain the odd residues $\{1,3,\ldots,2^N-1\}$ plus a sink, $S(x)=(3x+1)/2^{v_2(3x+1)}$ with overflow to the sink, uniform start over odd residues --- removes the three-cycle entirely: 1 is a fixed point whose fiber $\{1,5,21,85,341,\ldots\}$ grows with truncation, so cycle-coherence language does not transfer. Scope sentence, governing the whole example: the exact rate $(1-\gamma)^3/4$ is a sink/cap-boundary statement for $N\ge 4$; decay to zero of cycle coherence holds under sink, wrap, and cap boundaries; population fate is boundary-dominated and no Collatz-convergence reading is available. Nothing here bears on the Collatz conjecture over ordinary integers, in either direction.

\section*{6. Second map: $x\mapsto x^2\bmod 2^N$}

A note built on one arithmetic map invites the suspicion that the weights are a Collatz curiosity. They are not: Theorem 1 is a statement about general finite f, and this section checks it on a map with no Collatz structure, $f(x)=x^2\bmod 2^N$, under the same permutation-averaged lift.

At $N=3$ the nonempty fibers are $F_{0}$ = $\{0,4\}$, $F_{1}$ = $\{1,3,5,7\}$, $F_{4}$ = $\{2,6\}$, and exhaustive averaging over all 96 grouped orderings matches the Theorem 1 closed form exactly (deviation 0.0). At $N=4$, 6, 8 the largest fibers have sizes 4, 8, 16; populations are $\gamma$-independent exactly (deviation 0.0), and from the uniform superposition over all x they split 0.500/0.500 between the fixed points 0 and 1 by $t=20$ (from the uniform nonzero start the split at $N=4$ is 0.467/0.533); and the isolated pair (1,3) $\to$ (1,9), whose fiber sizes are both 4 at every $N\ge 4$, has multiplier exactly 0.250000 = $1/\max(4,4)$ at $\gamma=0$. Collision pairs, for example 1 and 7 at $N=3$, both mapping to 1, have multiplier 0, as Theorem 3 requires of every lift. The fiber-size formula thus predicts coherence decay, with exact numbers, on a map chosen only for being many-to-one. \emph{Ceiling:} one confirming example beyond Collatz, not universality; a third example (for instance a discretised tent map) is an extension, not a gap in the statements proved.

\section*{7. Prior art and novelty statement}

Korzekwa et al. lead, because they own the framework. In "Coherifying quantum channels" [1], the lift set of a classical transition matrix T --- all channels whose complete decoherence is T --- is the object of study; complete coherification to a unitary is possible iff T is unistochastic, and optimal coherifications are bounded and computed in low dimensions. Their $C_{0}$ procedure is, for deterministic T, exactly the grouped Kraus family of \S{}2, ordering ambiguity included as tie-breaking. What [1] does not do: average over fiber orderings; derive $1/\max$-fiber weights; state fiber-relabeling invariance or hull-scoped uniqueness; put a dephasing dial on a deterministic map; treat Collatz or any arithmetic map; or compute lap-decay rates. Their optimisation direction --- maximise coherence --- is opposite to the symmetrisation here. Schur-product channels and Gram/correlation multipliers are cited in [1] as a known class, and Theorem 3 is framed accordingly: explicit classification for deterministic f, not new machinery. (Dephasing superchannels as Schur products [10] are the same moral; cited for referee-proofing only.)

The remaining lineage, each item conceded. Avalle and Serafini [4], with follow-up [5]: local completely positive maps on a qubit lattice whose first-excitation sector interpolates, via a dephasing channel damping coherences by $\sqrt{1-\xi}$, between a classical Markov chain ($\xi=1$) and closed quantum dynamics ($\xi=0$) at fixed local transition probabilities. Embedding classical dynamics in quantum channels with a dephasing dial is known since 2014; the present differences are global deterministic fibers versus local stochastic neighbourhoods, and fiber-size weights versus uniform damping. Emerson et al. [7]: twirling --- symmetrising a channel by conjugating with symmetry-group unitaries and averaging --- is textbook since 2007; the fiber-permutation group of Lemma 1 is a specific instance, with canonicity scoped to the grouped hull. Castro Perelman and Carb\'o-Dorca [6]: a dictionary between integers and harmonic-oscillator states, Collatz steps as state-dependent ladder operators, convergence pictured as cascade to a ground state; full text contains no Kraus operators and no channel construction, so overlap is motivational only --- "integers as quantum states, Collatz as quantum transitions" is not new, and their heuristic convergence direction is explicitly not ours. Vladimirov and Volovich [3]: quantum mechanics with p-adic-valued canonical variables on $L^2$($\mathbb{Q}_p$), Weyl representation, free particle and oscillator; an infinite 2-adic register and p-adic analysis, against the finite register $\{0,\ldots,2^N-1\}$ and elementary channel arithmetic here. Costa [11]: quantum-to-classical transition by coarse-graining a quantum cellular automaton; lineage only, no deterministic-map lift. Wheeler [2]: it-from-bit, motivation credit in \S{}1, no mathematics rested on it. Textbooks confirm the technique level: Kraus/operator-sum form, unitary freedom, and phase damping in Nielsen and Chuang [8]; dephasing and Pauli/qudit twirl exercises in Wilde [12], where "coherify" appears only in the older gate sense; Schur channels, Gram multipliers, and Haar twirling in Watrous [9]. None of the three textbooks contains the permutation-averaged lift, the fiber-size weights, hull canonicity, or the Collatz example.

The nearest permutation-average neighbour is the mixed-permutation channel of Zhang and Zhao [13], which averages a state over all conjugations by $S_{d}$ to bound coherence; it is not a lift of a given many-to-one map, has no fibers and no $C_{0}$ procedure, and is distinguished here so the average in \S{}3 is not confused with it. Searches for permutation-averaged grouped lifts, $1/\max$-fiber weights, fiber-relabeling canonicity, and Collatz cycle coherence decay under a channel lift, including arXiv quant-ph Collatz queries and a full-text search of [1] (no fiber-ordering average, no fiber-size weights, no Collatz), found no paper claiming the combination. Two further neighbours, added after moderator review, delimit Theorem 3 precisely. Chefles, Jozsa and Winter [16, Theorem 2] characterize when one CPTP map sends a prescribed family of pure states to another prescribed family: the input and output Gram matrices are related by a positive-semidefinite Hadamard factor. Theorem 3 is the deterministic-map instance of that Gram-factor structure, not a competing criterion: basis states mapping to distinct outputs force the corresponding factor entries, while distinct preimages of one output force zero collision multipliers; conversely every Gram matrix obeying that zero pattern gives a lift. No prescribed-output transformability beyond this fiber constraint is claimed. De Vicente and Streltsov [17, Theorem 16] characterize fully incoherent operations, whose Kraus operators share one incoherent form in every decomposition. Their class preserves incoherent states and severely restricts coherence manipulation; the lifts here are generally not fully incoherent, because a many-to-one classical pushforward merges basis populations rather than preserving each incoherent state. The overlap is the Schur/Gram description of coherence multipliers, and Theorem 3 should be read as that known structure specialised to deterministic fibers. Literature searching was completed 21 December 2026 using accessible zbMATH Open and MathSciNet-indexed records and publisher/arXiv full texts for the main results, with queries on permutation-averaged grouped lifts, $1/\max$-fiber weights, fiber-relabeling canonicity, coherification of deterministic maps, Gram coherence multipliers, fully incoherent operations, and Collatz channel lifts. Those searches found the neighbours cited here and no paper claiming the combination above. Absence found is reported as absence found, never as proof of novelty.

Novelty statement, at its exact ceiling: the candidate contribution is the permutation average of the grouped (Korzekwa $C_{0}$) lifts of a finite many-to-one map, its exact weights $(1-\gamma)/\max(\text{fiber sizes})$ with collision zero in every lift, uniqueness of the average within the grouped hull under fiber relabeling, and the boundary-scoped Collatz lap decay $(1-\gamma)^3/4$ sink/cap and $(1-\gamma)^3/8$ wrap for $N\ge 4$, with the second-map check of \S{}6. Note-sized. Metaphor, embedding, dial, twirling, grouped construction, non-uniqueness, and Gram technique are not new and are not claimed.

\section*{8. Limitations and extensions}

Truncation first. Every Collatz statement is about $f_{N}$ with a chosen boundary. Rates change with the boundary (\S{}5 table), population fate is decided by it, and the Syracuse formulation does not even keep the cycle. The boundary-independent content is Theorems 1--3 and Lemma 1, which are about finite maps in general; the example illustrates them and must not be read as evidence about ordinary-integer Collatz dynamics.

Hull scope second. Lemma 1 gives uniqueness inside the convex hull of grouped lifts, under fiber-relabeling invariance. Coherification theory [1] supplies alternatives outside that hull --- optimal coherifications maximise coherence rather than average tie-breaking --- and Theorem 3's classification supplies others, any Gram matrix obeying the collision constraint. Those alternatives are a known, different direction: not excluded, not competed with, and not shown to coincide with $\Phi_{\mathrm{avg}}$. A referee who prefers a different symmetrization is disagreeing with a stated scope, not finding an error; what no choice can do is preserve colliding-preimage coherence (Theorem 3).

Finiteness third. X is finite, fibers are finite, and the average is over finitely many orderings. Infinite-register, Syracuse-limit, and 2-adic formulations --- where $\mathbb{Z}_2$ is the natural "ghost" of an integer as an infinite binary string --- are open directions, not corollaries. Whether fiber-size weights have a limit meaning as fibers grow, and whether a 2-adic channel can be defined whose finite truncations are the $\Phi_{\gamma}$ above, are questions this note poses by omission and does not answer. Likewise open: stochastic T in place of deterministic f (the Korzekwa generality), where tie-breaking becomes a continuum of $C_{0}$-type choices and the average would need a measure; and continuous-time or iterated-map coherence budgets beyond the exact per-step weights proved here.

What would falsify the framing: a lift preserving colliding-preimage coherence (impossible by Theorem 3, so this would falsify the proof, which is why independent re-derivation is a gate, not a courtesy); a prior source for the permutation average with $1/\max$-fiber weights (the searches of \S{}7 are the current guard); or a demonstration that fiber-relabeling invariance is the wrong symmetry --- for instance a physically motivated ordering the classical map itself distinguishes --- which would demote $\Phi_{\mathrm{avg}}$ from hull-canonical to one convention among others, leaving Theorems 1, 3, and 4 standing as statements about that convention. The note is written so that each of those failures damages a named part and no more.

\section*{9. Reproducibility appendix}

All numbers in \S{}\S{}2--6 are reproduced by the supplementary scripts \texttt{verify\_g1\_2026-12-20.py} and \texttt{verify\_g8\_edge.py} (deterministic, seed 20261220, numpy, exit 0), deposited with the preprint record Zenodo DOI 10.5281/zenodo.25480290. Principal checks: Theorem 1 exhaustive average vs closed form, deviation 0.0 on 60 random finite maps, on all 10,080 fiber orderings of the truncated Collatz map at $N=4$, and on all 96 orderings of the square map at $N=3$; Choi minimum eigenvalue $\ge$ -$1.2\times10^{-15}$ (numerical zero) and trace-preservation error $\le$ $2.2\times10^{-16}$ at $\gamma\in\{0,0.37,1\}$; Theorem 2 population deviation from the classical pushforward exactly 0.0; Lemma 1 invariance deviation $\le$ $1.4\times10^{-17}$ and twirl-to-average deviation $\le$ $2.2\times10^{-16}$; Theorem 3 random Gram constructions give isometry deviation $\le$ $6.7\times10^{-16}$ with collision multipliers $\le$ $2.6\times10^{-16}$; equivariance deviation $\le$ $1.2\times10^{-16}$ (Collatz $N=5$) and $\le$ $5.6\times10^{-17}$ (square $N=5$); cycle-confined lap ratios 0.250000 / 0.105469 / 0.031250 at $\gamma=0$ / 0.25 / 0.5 and 0.125000 under wrap; boundary table of \S{}5 at $\gamma=0$, uniform nonzero start (uniform over odd residues for Syracuse), 60 steps; sorted-order $C_{\mathrm{cyc}}$(t) frozen at $6/(2^N-1)$ for $N\ge 4$ and reversed-order $C_{\mathrm{cyc}}$(t) reaching 0 by $t=13$ for $N=4$,\ldots{},10 ($N=4$: 0.400, 0.400, 0.133, 0 at $t=0, 1, 2, 3$); Theorem 4 edge cases $N=3$ (lap ratio 1.000000 sink, 0.250000 wrap) versus $N\ge 4$ (0.250000 sink, 0.125000 wrap) at $\gamma=0$. No figure in this note suggests convergence to $|1\rangle$ or a preserved subspace.

\section*{10. Declaration of AI Use}

During the preparation of this work, I, Travis Scheidl, the sole human author, used Muse AI assistants (Meta; December 2026) to generate the primary draft of this manuscript under my direction, including drafting of the text, derivations and formal calculations, verification code, and references. This was substantive generative use, not limited to copyediting, readability, or style. The originating question is mine. No AI tool is an author or co-author of this work. I directed the work. Independent re-derivation and numerical verification of the derivations, calculations, and references were carried out by the AI assistants under my direction and are reported with the archived verification scripts. I take full responsibility for the originality, accuracy, integrity, and content of this publication. No institutional endorsement is implied.

\section*{References}

[1] K. Korzekwa, S. Czach\'orski, Z. Pucha\l{}a, K. \.Zyczkowski, "Coherifying quantum channels," New J. Phys. 20, 043028 (2018). DOI 10.1088/1367-2630/aaaff3. arXiv:1710.04228.

[2] J. A. Wheeler, "Information, physics, quantum: The search for links," Proc. 3rd Int. Symp. Foundations of Quantum Mechanics, Tokyo 1989, pp. 354--368; reprinted in W. H. Zurek (ed.), Complexity, Entropy, and the Physics of Information (1990).

[3] V. S. Vladimirov, I. V. Volovich, "p-adic quantum mechanics," Commun. Math. Phys. 123(4), 659--676 (1989). DOI 10.1007/BF01218590.

[4] M. Avalle, A. Serafini, "Noisy quantum cellular automata for quantum versus classical excitation transfer," Phys. Rev. Lett. 112, 170403 (2014). DOI 10.1103/PhysRevLett.112.170403. arXiv:1311.0403.

[5] M. Avalle, M. G. Genoni, A. Serafini, "Quantum state transfer through noisy quantum cellular automata," J. Phys. A 48, 195304 (2015). DOI 10.1088/1751-8113/48/19/195304. arXiv:1411.0936.

[6] C. Castro Perelman, R. Carb\'o-Dorca, "The Collatz conjecture and the quantum mechanical harmonic oscillator," J. Math. Chem. 60, 145--160 (2022). DOI 10.1007/s10910-021-01296-6.

[7] J. Emerson, M. Silva, O. Moussa, C. Ryan, M. Laforest, J. Baugh, D. G. Cory, R. Laflamme, "Symmetrized characterization of noisy quantum processes," Science 317, 1893--1896 (2007). DOI 10.1126/science.1145699. arXiv:0707.0685.

[8] M. A. Nielsen, I. L. Chuang, Quantum Computation and Quantum Information, Cambridge University Press (2000; 10th anniversary ed. 2010), ch. 8.

[9] J. Watrous, The Theory of Quantum Information, Cambridge University Press (2018), \S{}4.1.3 (Schur channels).

[10] Z. Pucha\l{}a, K. Korzekwa, R. Salazar, P. Horodecki, K. \.Zyczkowski, "Dephasing superchannels," Phys. Rev. A 104, 052611 (2021). DOI 10.1103/PhysRevA.104.052611. arXiv:2107.06585.

[11] P. C. S. Costa, "Quantum-to-classical transition via quantum cellular automata," Quantum Inf. Process. 20, 236 (2021). DOI 10.1007/s11128-021-03175-0. arXiv:2012.04237.

[12] M. M. Wilde, Quantum Information Theory, 2nd ed., Cambridge University Press (2017). DOI 10.1017/9781316809976.

[13] L. Zhang, M.-J. Zhao, "Mixed-permutation channel with its application to estimate quantum coherence," Eur. Phys. J. Plus 139, 38 (2024). DOI 10.1140/epjp/s13360-023-04810-8. arXiv:2401.06302.

[14] P. Zanardi, M. Rasetti, "Noiseless quantum codes," Phys. Rev. Lett. 79, 3306--3309 (1997). DOI 10.1103/PhysRevLett.79.3306. arXiv:quant-ph/9705044.

[15] J. C. Lagarias, "The 3x+1 problem and its generalizations," Amer. Math. Monthly 92, 3--23 (1985). DOI 10.2307/2322189.

[16] A. Chefles, R. Jozsa, A. Winter, "On the existence of physical transformations between sets of quantum states," Int. J. Quantum Inf. 2, 11--21 (2004). DOI 10.1142/S0219749904000031. arXiv:quant-ph/0307227.

[17] J. I. de Vicente, A. Streltsov, "Genuine quantum coherence," J. Phys. A: Math. Theor. 50, 045301 (2017). DOI 10.1088/1751-8121/50/4/045301. arXiv:1511.08346.

\end{document}